\documentclass{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,tikz}
\usepackage{needspace}
\usepackage{upquote}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcount\gridcolumn
\newcommand{\drawmarkrow}[1]{%
  \ifx#1\relax
    \let\nextgridbit\relax
  \else
    \ifnum#1=1 \fill (\the\gridcolumn,\gridrow) circle[radius=.26];\fi
    \advance\gridcolumn by 1
    \let\nextgridbit\drawmarkrow
  \fi
  \nextgridbit
}
\newcommand{\drawmarkgrid}[2]{%
  \draw[gray!60] (-.5,-.5) rectangle (#1-.5,#1-.5);
  \foreach \rowbits [count=\gridrow from 0] in {#2}{%
    \gridcolumn=0
    \expandafter\drawmarkrow\rowbits\relax
  }%
}

\title[Full-degree spanning trees on square grids]
  {The Full-Degree Spanning Tree Problem on Square Grids}
\author{Michael Paciullo}
\hypersetup{pdfauthor={Michael Paciullo},
  pdftitle={The Full-Degree Spanning Tree Problem on Square Grids}}

\begin{document}
\begin{abstract}
  We determine the maximum number of full-degree vertices in a spanning tree of the
  \(n\times n\) square grid for every positive \(n\), and give constructions
  attaining the maximum. The formula separates into three cases according
  to \(n\bmod 3\), with the optimum one below the rounded certificate
  bound when \(n\equiv35\pmod{42}\). The proof combines explicit forests,
  rational upper-bound certificates, and a separate exclusion of equality
  on the exceptional progression. The graph-theoretic result is formalized
  in Lean~4, with finite certificate checks evaluated natively.
\end{abstract}
\maketitle

\section{Introduction}

Let \(G_n\) be the graph on \(\{0,\ldots,n-1\}^2\) in which two vertices
are adjacent if their coordinates differ by \(1\) in exactly one
coordinate and agree in the other. A vertex \(v\) has \emph{full degree}
in a spanning tree \(T\) of \(G_n\) if \(\deg_T(v)=\deg_{G_n}(v)\).
In particular, a corner or boundary vertex can have full degree.
Write \(P(n)\) for the largest number of such vertices.

Bhatia, Khuller, Pless, and Sussmann studied the full-degree spanning
tree problem on general graphs~\cite{bhatia2000}; it remains NP-hard
on bipartite planar graphs~\cite{broersma2000}. Acquaviva's thesis,
advised by Deepak Bal, gives exact formulas for grids with two or three
rows and proves that the optimum on an \(m\times n\) grid is asymptotic
to \(mn/3\) as both dimensions tend to infinity~\cite[Chapter~3]{acquaviva2023}.
Acquaviva and Bal also studied random regular graphs~\cite{acquavivaBal2024}.

\begin{theorem}\label{thm:square}
  For positive \(n=3k+s\), with \(s\in\{0,1,2\}\), the value of \(P(n)\)
  is given by
  \[
  \begin{array}{@{}cll@{}}
  \toprule
  s & \text{Range} & P(n)\\
  \midrule
  0 & k\ge 1 & 3k^2+3k-2\\
  1 & k\ge 5 & 3k^2+5k+\left\lfloor(3k-13)/10\right\rfloor\\
  2 & k\ge 6 & 3k^2+7k-\left\lfloor(k-5)/7\right\rfloor
                  -\mathbf{1}_{n\equiv35\pmod{42}}\\
  \bottomrule
  \end{array}
  \]
  Here \(\mathbf{1}_{n\equiv35\pmod{42}}\) equals \(1\) on the indicated
  progression and \(0\) elsewhere. The remaining values are
  \[
  \begin{array}{@{}c|rrrrrrrrrrr@{}}
    n    & 1 & 2 & 4 & 5 & 7 & 8 & 10 & 11 & 13 & 14 & 17\\
    P(n) & 1 & 2 & 8 & 11 & 22 & 27 & 42 & 49 & 68 & 77 & 110 .
  \end{array}
  \]
\end{theorem}

\needspace{6\baselineskip}
Lucena and da Cunha tested exact optimization algorithms on rectangular
grids~\cite[Section~4.1 and Supplementary Table~5]{lucena2024}. They
certified \(P(10)=42\) and reported \(149\le P(20)\le155\), without
certifying the latter optimum. Theorem~\ref{thm:square} gives
\(P(20)=150\) and determines the exact value at every square size.

For instance, at \(n=35\) the rounded upper bound for \(s=2\) gives
\(440\), but the optimum is \(439\). The exceptional correction comes
from the structure required for equality in the upper bound.
Sections~\ref{sec:residue-zero}--\ref{sec:residue-two} prove the three
parts of the theorem. Appendix~\ref{sec:reproducibility} locates the
formal proof and the implementation of the constructions.

\section{Forced forests and certificates}\label{sec:method}

For \(F\subseteq V(G_n)\) let
\[
  E(F)=\{uv\in E(G_n):u\in F\ \text{or}\ v\in F\}.
\]
We call the vertices of \(F\) \emph{marked} and say that \(F\) is
\emph{feasible} if \((V(G_n),E(F))\) is a forest. The following
criterion is the square-grid specialization of the forest formulation
of Bhatia et al.~\cite[Section~4.1 of the technical report]{bhatia2000},
also stated by da Cunha et al.~\cite[Proposition~1]{daCunha2015}.

\begin{lemma}\label{lem:forced}
  A set \(F\) is feasible if and only if some spanning tree of \(G_n\)
  has full degree at every vertex of \(F\).
  In particular \(P(n)=\max\{|F|:F\text{ is feasible}\}\), and every
  subset of a feasible set is feasible.
\end{lemma}
\begin{proof}
  A tree having full degree at every vertex of \(F\) contains \(E(F)\).
  Conversely, if \(E(F)\) is acyclic, repeatedly join two of its
  components by a grid edge until there is one component. Such an edge
  exists at every step by connectivity of \(G_n\); adding it creates no
  cycle. The resulting tree contains \(E(F)\). The maximum identity
  follows in both directions, and deleting marks only removes forced
  edges.
\end{proof}

The last assertion allows an upper-bound proof to exclude a single
cardinality: to show \(P(n)\le b\), it suffices to exclude a feasible set
of size \(b+1\). A lower bound needs only a feasible set of the desired
size. The completion step in the proof of Lemma~\ref{lem:forced} then
gives an actual spanning tree.

\begin{figure}[ht]
  \centering
  \begin{tikzpicture}[x=8mm,y=-8mm]
    \foreach \i in {0,1,2}
      \draw[gray!55,thin] (\i,0)--(\i,2) (0,\i)--(2,\i);
    \draw[very thick] (1,0)--(2,0)--(2,2)--(0,2)--(0,1)
      (1,2)--(1,1);
    \draw[dashed,thick] (0,0)--(1,0);
    \foreach \x in {0,1,2}
      \foreach \y in {0,1,2}
        \fill[black!60] (\x,\y) circle (1.2pt);
    \foreach \x/\y in {2/0,0/2,1/2,2/2}
      \fill (\x,\y) circle (2.7pt);
  \end{tikzpicture}
  \caption{Four marked vertices in \(G_3\). Thick solid edges are
    forced. The dashed edge joins the two components to give an optimal
    spanning tree.}
  \label{fig:forced}
\end{figure}

Here are two simple restrictions used to motivate the more detailed
certificates. First, a unit square must have a side with both endpoints
unmarked: otherwise all four of its sides are forced and form a cycle.
In particular, opposite corners cannot both be marked. This pair is
an edge in the conflict graph of Lucena and da Cunha~\cite[Section~2]{lucena2024}.
Second, define the boundary weight
\(b(F)=\sum_{v\in F}(4-\deg_{G_n}(v))\). For \(n\ge2\) this counts
each marked noncorner boundary vertex once and each marked corner
twice. For a nonempty feasible set \(F\), the induced graph \(G_n[F]\)
is a subgraph of the forced forest. If it has \(r\) components, then
\[
  |E(F)|=4|F|-b(F)-|E(G_n[F])|=3|F|-b(F)+r.
\]
Since \(|E(F)|\le n^2-1\) and \(r\ge1\), we get
\(3|F|\le n^2-2+b(F)\). This bound alone does not resolve the boundary
contribution with the accuracy needed in Theorem~\ref{thm:square}.

\subsection{How the finite certificates give uniform bounds}

Da Cunha et al.~\cite{daCunha2015} and Lucena and da Cunha~\cite{lucena2024}
use valid inequalities in exact algorithms for individual instances.
Here we use counts of local configurations to obtain bounds that hold
uniformly over infinite families of square sizes. For example, in each
\(3\times3\) window look at its upper-left unit square. The number of
windows where that square has a given four-bit pattern equals the sum
of the counts of all nine-bit window patterns with that upper-left
restriction. Both counts run over the same window origins. A square
near the boundary may not be the upper-left square of any window, so
one cannot substitute a count over all squares. The proof keeps
separate position types to account for such boundary differences.

\begin{lemma}[Certificate inequality]\label{lem:certificate}
  Suppose a class of feasible sets on side \(n\) gives nonnegative
  count vectors \(x\) with score \(c^\mathsf{T}x\). Let
  \(Ax\le b(n)\) and \(Hx=d(n)\) hold for all these vectors.
  If rational vectors \(y,z\) satisfy
  \[
    y\ge0,\qquad A^\mathsf{T}y+H^\mathsf{T}z\ge c,
  \]
  then every set in the class has score at most
  \(y^\mathsf{T}b(n)+z^\mathsf{T}d(n)\).
\end{lemma}
\begin{proof}
  Multiply the coefficient inequality by \(x\), then use \(Ax\le b(n)\)
  with \(y\ge0\) and use \(Hx=d(n)\) with \(z\) unrestricted.
\end{proof}

A finite certificate can therefore be used at arbitrarily large \(n\)
once two obligations are met: the types and incidences in the coefficient
check cover the larger board, and the normalization counts and other
right-hand sides have been evaluated at the larger size. The latter
counts may be polynomial even though the optimum of the relaxation is
unknown. The bounds below use fixed certificates with computed
normalization counts; rounding is applied to the resulting bound on an
integer score.

\section{Sides divisible by three}
\label{sec:residue-zero}

\begin{theorem}
For every integer \(k\geq 1\),
\[
  P(3k)=3k^2+3k-2.
\]
\end{theorem}

\paragraph{Construction.}
For \(k\geq 7\) the construction specifies the unmarked set \(U_k\)
by placing two top cap rows, the row word \(W_k\), and two bottom cap
rows in that order. Each pattern specifies the unmarked sites of its
row. An ordinary row \(R_a\) uses column \(3i+1\) in every triple
\(0\leq i<k\), together with \(3i+2\) for \(i\leq a\) and
\(3i\) for \(i>a\). A seam row \(S_a\) is \(R_a\) with column \(3a+2\)
removed. The initial word is
\[
  W_7 =
  R_4\,R_3\,R_2\,S_2\,R_1\,R_0\,S_0\,R_0\,S_1\,
  R_1\,R_2\,S_3\,R_3\,S_4\,R_4\,R_5\,R_6 .
\]
The recursion is \(W_{k+1}=R_{k-2}S_{k-2}W_k R_k\), with all
patterns read at the new width. The word has \(3k-4\) rows,
of which \(k-2\) are seams. The cap rows, in order from
top to bottom, have no unmarked sites, all sites unmarked,
columns \(1,\ldots,3k-1\) unmarked, and just column \(1\) unmarked
(in zero-based coordinates). Hence
\[
 |U_k|=6k+2k(3k-4)-(k-2)=6k^2-3k+2.
\]
To certify that \(F=V(G_{3k})\setminus U_k\) is feasible, use the planar
dual, with one vertex for each unit face and one for the exterior.
Keep a dual edge when both endpoints of its primal edge are in \(U_k\).
These are precisely the dual edges complementary to \(E(F)\). If
\(E(F)\) contained a cycle, the faces inside it would have no path to
the exterior in this dual.

The construction proves dual connectivity by maintaining paths from
the interior face rows to a distinguished face adjacent to the
exterior. The path invariant uses a restricted dual graph whose
edges persist under widening. It is checked at \(k=7\). In the step
from \(k\) to \(k+1\), the persistent paths are translated two rows
down; a bridge joins the translated distinguished face to the new
one. The new top and appended interior rows attach to the translated
interior, and the new right slab has paths to the new distinguished
face. The two outer face rows are handled by the boundary attachment
lemmas. This gives an acyclic \(E(F)\) with \(9k^2-|U_k|\) marks.
The count is \texttt{uResidueZero\_card}; the invariant and its
acyclicity consequence are \texttt{persistentResidueZeroCertificate}
and \texttt{forced\_compl\_uResidueZero\_isAcyclic} in the
\texttt{ResidueZero} construction files. For \(1\leq k<7\) the
individual constructions are collected in
\nolinkurl{matchingDiagonalConstructions_residueZeroFinite}.

\paragraph{Local upper certificate.}
Let \(n=3k\) with \(k\geq4\), and let \(E(F)\) be a forest. Orient
its edges toward one root per component, choosing the upper-left
corner as the root of its component. A \emph{star} records the mark
bit of its central vertex, the four neighbour bits (zero off the
board), and the direction of its outgoing forced edge, or a root
symbol if there is no outgoing edge. A \emph{patch} records the
nine mark bits in a \(3\times3\) window
(Figure~\ref{fig:local-records}). A star or patch is
\emph{physical} if it is read at a specified location from the actual
marked set and, for a star, the chosen forest orientation. The
certificate also checks candidate records satisfying local tests,
without requiring that each candidate extend to a whole forest.
A physical star cannot have
marked neighbours in consecutive compass directions: their marks
would force a unit cycle. Its outgoing direction, if present, must
use a forced edge. Similarly, a physical patch cannot contain any
of the thirteen forbidden submasks in \texttt{maskOK}: each covers
all edges of a cycle inside the patch.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=6mm,y=-6mm,every node/.style={font=\small}]
    \node at (1,-.7) {(a) Star};
    \node at (4.6,-.7) {(b) Patch};
    \node at (11.1,-.7) {(c) Tile word};
    \draw[gray!60] (1,0)--(1,2) (0,1)--(2,1);
    \foreach \x/\y in {1/0,1/1,2/1,1/2}
      \filldraw[fill=white] (\x,\y) circle (1.6pt);
    \fill (0,1) circle (2pt);
    \draw[->,thick,shorten <=3pt,shorten >=3pt] (1,1)--(0,1);
    \begin{scope}[shift={(3.6,0)}]
      \foreach \i in {0,1,2}
        \draw[gray!60] (\i,0)--(\i,2) (0,\i)--(2,\i);
      \foreach \x in {0,1,2}
        \foreach \y in {0,1,2} {
          \pgfmathtruncatemacro{\sitebit}{3*\y+\x}
          \filldraw[fill=white] (\x,\y) circle (1.6pt);
          \node[anchor=north west,inner sep=2pt]
            at (\x,\y) {\scriptsize \sitebit};
        }
      \fill (0,1) circle (2pt) (0,2) circle (2pt);
    \end{scope}
    \foreach \x/\m in {7.1/64,10.1/72,13.1/72} {
      \draw[gray!65] (\x-.5,-.35) rectangle ++(2.8,2.75);
      \foreach \i in {0,1,2}
        \draw[gray!60] (\x+\i,0)--(\x+\i,2) (\x,\i)--(\x+2,\i);
      \foreach \i in {0,1,2}
        \foreach \j in {0,1,2}
          \filldraw[fill=white] (\x+\i,\j) circle (1.6pt);
      \fill (\x,2) circle (2pt);
      \ifnum\m=72\relax
        \fill (\x,1) circle (2pt);
      \fi
      \node at (\x+1,2.9) {\(\m\)};
    }
  \end{tikzpicture}
  \caption{Local records. Filled circles are marked. (a) The central
    vertex points west along a forced edge. (b) The patch at the same
    location agrees with the star on their five shared marks or blanks.
    Its marked positions \(3\) and \(6\) give mask \(2^3+2^6=72\).
    (c) Patch windows may overlap; the tiles here are disjoint.
    Read their masks from left to right to obtain the tile word \(64,72,72\).}
  \label{fig:local-records}
\end{figure}

The certificate assigns integer charges to stars and patches, summed
over the eight symmetries of the square. A star charge includes a
normalization term, a root term, the objective term
\(-\lambda\) times its mark bit per symmetry, and signed incidence
terms. A patch charge contains a normalization term and signed
incidence terms. There are three types of matching data:
the marks and arrow on a grid edge read from its two ends; the
mark pattern at a star restricted to a patch that contains it; and
the mark bits in the common strip of two adjacent patches.
In each case the two readings of the same data carry opposite
charges. Thus their sums vanish on the physical grid, separately
in each symmetry. Root charges are nonpositive. Let \(B(n)\) be the
normalization budget in one view plus the fixed allowance from the
chosen corner. At scale \(\lambda=4373984\), the sums \(S\) and \(T\)
of star and patch charges satisfy
\[
   0\leq S+T\leq 8 B(n)-8\lambda |F|.
\]

Here are the finite and geometric obligations behind this inequality.
\begin{enumerate}
\item The eight-view charge is nonnegative at every admissible star
  and patch on sides \(12,15,18,21\).
  At each star site the replay ranges over the two values of the
  central mark bit,
  \(16\) neighbour masks and \(5\) direction symbols; at each patch
  origin it ranges over all \(512\) masks. The admissibility tests
  above determine the entries to check.
\item On side \(21+3j\), \(j\geq0\), star and patch locations can be
  represented at side \(21\) without changing any charge lookup or
  admissibility test. In each axis the representative preserves
  the distance to the nearer end in the six-position boundary
  bands and the residue modulo three in the interior. The argument
  applies to both the site square and the square of patch origins:
  it preserves the reflected labels, the nearby incidence queries
  and the off-board sentinel.
\item The incidence cancellations and the corner bound hold on the
  original board. The normalization budget is computed there as
  well. Adding three positions to an axis inserts one of each
  interior phase in the label sum; taking the product of the two
  axis sums gives a quadratic in \(j\). Its three coefficients give
  \[
     B(21+3j)/\lambda=166+45j+3j^2 .
  \]
  The direct budgets at \(12,15,18\), divided by \(\lambda\), are
  \(58,88,124\), respectively.
\end{enumerate}
In Lean, \texttt{starChecks} and \texttt{patchChecks} perform the
local replays; \texttt{star\_nonneg} and \texttt{patch\_nonneg}
use the transport. The physical inequality uses
\nolinkurl{physical_marginals_zero} and
\nolinkurl{cancellation_of_marginals}.
The budget identity is \texttt{budget\_eq\_score}. Dividing by
\(8\lambda\) gives the required upper bound throughout \(k\geq4\).

\paragraph{The three smaller upper bounds.}
The \(3\times3\) maximum is \(4\)
(\nolinkurl{maxPreserved_three_three}). At side \(6\), tile the
board by four disjoint \(3\times3\) patches; the admissible-mask
check bounds each by four marks. At side \(9\), a Boolean
certificate excludes a set of \(35\) marks. The clauses count mark bits and
require an edge with both endpoints unmarked on each listed cycle.
The list includes rectangles and additional perimeters checked to
be simple grid cycles. Every forest with \(35\) marks would give a
satisfying assignment; the LRAT replay proves unsatisfiability.
These proofs are \texttt{ResidueZero.maxPreserved\_six} and
\texttt{ResidueZero.Nine.maximum\_eq}. With the lower witnesses,
the final equality is \texttt{ResidueZero.maxPreserved\_three\_mul}.

\section{Sides congruent to one modulo three}
\label{sec:residue-one}

\begin{theorem}
For \(k\geq1\),
\[
 P(3k+1)=C(k),\qquad
 C(k)=3k^2+5k+\max\!\left\{0,\left\lfloor\frac{3k-13}{10}
                                            \right\rfloor\right\}.
\]
Also \(P(1)=1\).
\end{theorem}

\paragraph{The comb construction.}
For \(k\geq5\), put \(n=3k+1\) and \(R=n-8\), with rows and
columns numbered from zero. Mark the first and last rows in full
and mark columns \(0,3,\ldots,3k\) in rows \(2,\ldots,R+1\).
Rows \(R+2,\ldots,R+5\) are given by a word of four-bit column
masks specifying marked sites; all remaining sites are unmarked.
A frontier sweep keeps
the component labels of the active ports. Every new edge is
inserted only between distinct components, and ports that are
retired disappear from the frontier while their edges remain in
the graph. The physical sweep includes the fixed comb and both
boundary rows and proves that the resulting forest contains all
of \(E(F)\). Figure~\ref{fig:comb} shows the marks at the smallest
width of the uniform construction.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=2.4mm,y=-2.4mm]
    \fill[gray!18] (-.5,9.5) rectangle (15.5,13.5);
    \drawmarkgrid{16}{
      1111111111111111,0000000000000000,
      1001001001001001,1001001001001001,
      1001001001001001,1001001001001001,
      1001001001001001,1001001001001001,
      1001001001001001,1001001001001001,
      1001001001001001,1001000000000001,
      1000010111110001,0010010000000100,
      0000000000000000,1111111111111111
    }
    \node[anchor=west] at (16,11.5) {\small Four-row cap};
  \end{tikzpicture}
  \caption{The \(100\) marked vertices in the comb on side \(16\).}
  \label{fig:comb}
\end{figure}

In each mask, bits \(0,1,2,3\), from least to most significant,
mark rows \(R+2,R+3,R+4,R+5\), respectively. Start with mask \(7\)
and repeat the following \(30\)-column block from left to right:
\[
\begin{gathered}
0,8,3,0,12,1,0,14,0,2,8,1,4,4,5,\\
4,4,1,8,2,0,14,0,1,12,0,3,8,0,7 .
\end{gathered}
\]
This block returns to the same frontier state and adds \(33\) marks.
Writing \(k=10q+r\) with \(3\leq r\leq12\), use \(q\) blocks and
append the length-\(3r\) word \nolinkurl{CombWord.ending}\((r)\) from
\href{https://github.com/map9959/grid-graphs/blob/6fc87a38777650b7d092b2f0f2fa8a786d3c5db8/lean/GridGraphs/Constructions/CombWord.lean#L50-L61}{the table of ten endings}.
The ending has \(3r+\lfloor(3r+7)/10\rfloor\) marks, and the
first column has three. Thus the word has length \(n\) and its
mark count, together with the fixed part, is
\[
  2n+R(k+1)+3k+3+\left\lfloor\frac{3k+7}{10}\right\rfloor=C(k).
\]
The word calculation is \texttt{CombWord.exists\_cap}; its
physical interpretation and score are assembled in
\texttt{squareMaskScore\_comb}. The small lower bounds are
included in \texttt{squareScore\_lower\_residue\_one}.

\paragraph{Upper bound with a pitch line.}
A pitch row has marks at exactly the columns divisible by three;
a pitch column is the transpose. Fix a pitch row with \(k\geq5\).
On each side its bonus \(b\) counts marks strictly on that side,
less \(k+1\) per row. Cut just above the pitch row when it has a
predecessor. The \(k+1\) vertical edges above its marks are the
\emph{spokes}; their upper and lower endpoints are the respective
caps' terminals, or teeth. Only spokes are forced across the cut:
a mark between teeth in the preceding row would force a unit-square
cycle with the nearest pitch-row mark.

In each cap, two terminals belong to the same class if they are
joined by a forced path in that cap. If there are \(c_+\) and
\(c_-\) classes, the two join ranks are \(k+1-c_+\) and \(k+1-c_-\).
Cut the spokes in a spanning tree extending the forced forest.
Each of the \(k+2\) resulting components contains a spoke endpoint,
and every terminal class stays within one component. Thus
\(c_++c_-\geq k+2\), so the ranks sum to at most \(k\).
If the pitch row is the top row, the upper cap is absent and has
rank and bonus zero. The lower cap has at least one terminal class,
so its rank is at most \(k\).

The cap certificate bounds the bonus \(b\) in terms of the join
rank \(j\):
\[
  10b-7j\leq 3k-13\quad (j<k),\qquad
  b\leq k-1\quad(j=k).
\]
For the certificate, both caps include a copy of the pitch row.
Putting that row back on the upper cap does not merge terminal
classes: each forced component along the row contains one tooth
and meets the upper cap only by its spoke. Nor does it change the
bonus, since the added row has exactly \(k+1\) marks. Padding the
resulting caps preserves the terminal partitions. Orienting each
forest gives an outgoing-edge record at each site.
A \emph{slit} is a vertical cut between columns; its record
lists, row by row, the two marks and direction information on the
horizontal edge crossing the cut. Weighted traces read successive
slits while sweeping across triples of columns. The bill \(B\) of the two
guarded half-traces satisfies \(4b=2(k+1)+2j-B\).
The orientation retains one terminal tooth from each terminal class.
Thus the number retained is \(t=k+1-j\), and the required bill bounds
are \(5B\geq 4t+32\) for \(t\geq2\) and \(B\geq6\) for \(t=1\).
These follow by excluding low-bill pairs of traces meeting at
the reflected slit. The automata record the normalized budget
\(B_{\rm prefix}-\lfloor4t_{\rm prefix}/5\rfloor\) and distinguish
retained counts \(0,1\) and the ten classes represented by
\(2,\ldots,11\). The replay checks all affordable budget splits
in the guarded-prefix extensions, from the slice immediately
below the allowed budget floor through normalized budget \(4\).
At budget \(5\) and above the envelope accepts all words.
It checks extensions from
prefix lengths \(0,\ldots,24\) and the stationary extension
from the length-\(25\) table to itself. The reflected products
use left length \(2\) and right lengths \(4,\ldots,25\).
For longer right halves the stationary table applies, and
adding ten retained teeth shifts both the raw cutoff and its
normalization by eight. Product closure certifies the exclusions
for words of arbitrary length, so the replay places no bound on
cap height.

The total mark count is \(n(k+1)\) plus the two bonuses.
If both ranks are less than \(k\), the bonuses sum to at most
\(\lfloor(13k-26)/10\rfloor\), which is at most
\(k-1+\lfloor(3k-13)/10\rfloor\). If one rank is \(k\), the
other is zero and the two cap inequalities give the latter
bound directly. This proves the upper \(C(k)\).
The physical argument includes the transposed cut and is
assembled in \texttt{PitchCut.pitch\_upper\_verified}, using
\texttt{CapSite.tables\_verified} and
\texttt{Slit.Replay.replay\_verified}.

\paragraph{Upper bound without a pitch line.}
For \(k\geq19\) there are two tail charts, at
\(n=58+6u\) and \(n=61+6u\), \(u\geq0\). To apply a chart to a
physical forest, count stars and \(3\times3\) patches, and record
data from the \(4\times4\) windows whose starting
coordinates are multiples of three. A \emph{rank face} records the
sixteen mark bits in one such window and the partition of its four
corners into connected classes. Connectivity is taken in the graph
on the whole board whose edges are forced by marks on rows or columns
of index divisible by three. A connecting path may leave the window
and return. The chart also counts consecutive local records along these
rows and columns, with auxiliary variables for the entire lines.
Each column of the certificate matrix represents a count variable,
and each row gives a constraint on the counts. The resulting count
vector has objective \(8|F|\) in the chart's normalization.

There are two parts to the certificate. The dual replay checks
the signs of the row multipliers, column domination on all
non-fixed columns, and the three coefficients of the weighted
right-hand side; the tail charts have zero positive residual.
The physical proof checks that the count vector is nonnegative,
vanishes on fixed columns, and satisfies the chart rows. It
verifies the root, line-flow, line-letter and normalization rows,
then proves that the remaining equality rows have zero signed
sum. The latter rows are exhausted by star-only, patch-only,
star--patch, patch--face and face--line overlaps. In each case the
two descriptions of an overlap are drawn from the same board.
The base replays identify the local coefficients, while transport
of the keys and cancellation on the physical board handle all
widths. In particular the normalization right-hand sides count
the fine-label classes at the actual width, using their exact
quadratic counts in \(u\). No-pitch enters the line checks; the
tail proof needs absence of pitch rows and columns only at
indices \(0,3,\ldots,3k\).

The weighted sum gives
\[
 |F|\leq 3k^2+\frac{21}{4}k-\frac{79}{64}.
\]
The unfloored comb expression exceeds this bound by
\(k/20-21/320>0\) throughout the tail, so integrality gives
\(|F|\leq C(k)\). The dual checks are \texttt{verified58} and
\texttt{verified61} in \texttt{NoPitch.Dual}. The physical row
assembly uses \nolinkurl{upper_of_face_overlaps},
\nolinkurl{face_patch_tail} and \nolinkurl{face_line_tail}.
\nolinkurl{maxPreserved_residue_one_tail} combines this with the
pitch branch and the lower witness.

\paragraph{Finite widths and conclusion.}
The small cases through side \(13\) give the five values in
Theorem~\ref{thm:square}.
For sides \(19,22,25,52\), the no-pitch branch uses individual
physical charts and finite dual replays, with the uniform pitch
bound covering the other branch. In these finite replays the
weighted bound, including the allowance for any positive column
residual, is strictly below \(C(k)+1\). The remaining sides
\(16,28,31,34,37,40,43,46,49,55\) use unrestricted finite
stencils in \texttt{FiniteOne}. They sum maxima over local star
and patch data with cancelling incidence charges; at side \(43\)
three stencils cover the cases obtained by splitting at seven
marks in each of the symmetry orbits of \((6,9)\) and
\((9,15)\). Once the first orbit has at least eight marks,
the second count is unnecessary.
This exhausts the residue-one sides below \(58\). The complete
case split is \texttt{GridGraphs.maxPreserved\_residue\_one}.

\section{Sides congruent to two modulo three}
\label{sec:residue-two}

For \(n=3k+2\) and \(k\geq 6\), put
\[
 T(k)=3k^2+7k,\qquad
 U(k)=T(k)-\left\lfloor\frac{k-5}{7}\right\rfloor .
\]
The residue-two formula is
\begin{equation}
 P(3k+2)=U(k)-\mathbf{1}_{k\equiv 11\pmod {14}}.
 \label{eq:residue-two-value}
\end{equation}
The six smaller sides \(2,5,8,11,14,17\) have values
\(2,11,27,49,77,110\), respectively. We give the lower construction
and the unrestricted upper inequality first, then explain how equality
in the integer upper bound is excluded on the exceptional progression.
The finite checks used below are identified by their Lean interfaces.

\subsection{Lower constructions and the period}

The correction in \(U(k)\) has seven rounding phases. The construction
also distinguishes the parity of \(k\): the advancing rows stop
differently on sides \(6a+2\) and \(6a+5\). The pair
\((k\bmod 7,k\bmod 2)\) repeats after \(14\) steps in \(k\), or \(42\)
in the side length. Table~\ref{tab:residue-two-period} gives a
sufficient construction period.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}cll@{}}
\toprule
\(k\bmod 7\) & \(k\) even & \(k\) odd\\
\midrule
0 & \(44\), delayed right front & \(23\), ordinary zipper\\
1 & \(68\), delayed right front & \(47\), upper-left repair\\
2 & \(50\), delayed right front & \(71\), upper-left repair\\
3 & \(74\), delayed right front & \(53\), upper-left repair\\
4 & \(56\), alternating bands  & \(35\), rail (\(U(k)-1\))\\
5 & \(38\), delayed right front & \(59\), ordinary zipper\\
6 & \(62\), delayed right front & \(41\), ordinary zipper\\
\bottomrule
\end{tabular}
\caption{Starting sides \(b\) for the constructions on \(n=b+42t\),
\(t\geq0\). The marked set has size \(U(k)\) except in the indicated
odd cell.}
\label{tab:residue-two-period}
\end{table}

The ordinary zipper uses rows of marks spaced three columns apart.
The two outer arrays of vertical lines advance towards the middle;
after the advancing rows, seven-row bands move the junction by one
pitch of three columns at a time. The five bottom rows close the
construction, with the last band possibly cut short. On adding \(42\)
to the side, the ordinary construction has seven more advancing rows
and five more seven-row bands. The upper-left repair shifts the marks
along a segment of the advancing front and inserts a mark at its end.
The delayed-right schedules omit the final right-front advance and
use the even-width version of the repair, with an additional waiting
row in the phase starting at \(38\).
The alternating version moves the tip back and forth in successive
bands and uses its own bottom closure. The exceptional rail is an
ordinary layout with the ending prescribed for its phase. These are
physical marking rules; their row predicates and end corrections are
specified in \texttt{LowerZipper}. Figure~\ref{fig:zipper-rail} shows
the ordinary zipper and the exceptional rail at their first widths.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=2.45mm,y=-2.45mm,baseline=(example.base)]
    \drawmarkgrid{23}{
      11111111111111111111001,
      00000000000000000000001,
      00100100100100100100101,
      10000100100100100100001,
      10010000100100100001001,
      10010010000100001001001,
      10010010010001001001001,
      10010010010001001001001,
      10010010010101001001001,
      10010010010001001001001,
      10010010010001001001001,
      10010010000101001001001,
      10010010100001001001001,
      10010010001001001001001,
      10010010001001001001001,
      10010010101001001001001,
      10010010001001001001001,
      10010010001001001001001,
      10000000101001001001001,
      10111100001001001001001,
      10000001001001001001001,
      00000000000000000000000,
      11111111111111111111111
    }
    \node (example) at (11,24) {\small Ordinary zipper, \(n=23\)};
  \end{tikzpicture}
  \qquad
  \begin{tikzpicture}[x=1.61mm,y=-1.61mm,baseline=(example.base)]
    \drawmarkgrid{35}{
      11111111111111111111111111111111001,
      00000000000000000000000000000000001,
      00100100100100100100100100100100101,
      10000100100100100100100100100100001,
      10010000100100100100100100100001001,
      10010010000100100100100100001001001,
      10010010010000100100100001001001001,
      10010010010010000100001001001001001,
      10010010010010010001001001001001001,
      10010010010010010001001001001001001,
      10010010010010010101001001001001001,
      10010010010010010001001001001001001,
      10010010010010010001001001001001001,
      10010010010010000101001001001001001,
      10010010010010100001001001001001001,
      10010010010010001001001001001001001,
      10010010010010001001001001001001001,
      10010010010010101001001001001001001,
      10010010010010001001001001001001001,
      10010010010010001001001001001001001,
      10010010010000101001001001001001001,
      10010010010100001001001001001001001,
      10010010010001001001001001001001001,
      10010010010001001001001001001001001,
      10010010010101001001001001001001001,
      10010010010001001001001001001001001,
      10010010010001001001001001001001001,
      10010010000101001001001001001001001,
      10010010100001001001001001001001001,
      10010010001001001001001001001001001,
      10000000101001001001001001001001001,
      10111100001001001001001001001001001,
      10000001001001001001001001001001001,
      00000000000000000000000000000000000,
      11111111111111111111111111111111111
    }
    \node (example) at (17,36.9) {\small Exceptional rail, \(n=35\)};
  \end{tikzpicture}
  \caption{Optimal marked sets of sizes \(196\) and \(439\).}
  \label{fig:zipper-rail}
\end{figure}

\begin{proposition}[Construction certificate]
\label{prop:residue-two-lower}
For every \(k\geq6\) there is a marked set \(F\) with \(E(F)\) acyclic
and
\[
 |F|=U(k)-\mathbf{1}_{k\equiv11\pmod{14}} .
\]
\end{proposition}

\begin{proof}
At \(k=6\) the separate side-\(20\) witness has \(150\) marks.
For \(7\leq k\leq38\), the finite construction replay in
\texttt{ResidueTwoLower} covers the stated scores, including the
separate initial masks at \(26,29,32\), before the corresponding
periodic layouts. For \(k\geq39\), each side is in exactly one chart
of Table~\ref{tab:residue-two-period}. Direct counts of the row
pieces, including the truncated band and the bottom closure, give
the asserted size (\texttt{marks\_card\_eq\_squareScore}).

For acyclicity, the uniform certificate uses layers of directed
forced edges, where each forced edge is admitted in both directions
at the initial layer. The terminal layer is empty. At each successive
layer, a straight continuation in that layer implies membership of
the preceding edge in the same layer, whereas a perpendicular
continuation in the previous layer implies membership of the
preceding edge in the successive one. Let \(r(e)\) be the number
of intermediate layers containing the directed edge \(e\). For
consecutive edges \(e,e'\) on a directed traversal,
\[
  r(e')\leq r(e)\quad\text{on a straight step},\qquad
  r(e')<r(e)\quad\text{on a turn}.
\]
The strict decrease follows because the perpendicular implication
uses the initial layer, which contains \(e'\), and the terminal
layer, which is empty. Every simple grid cycle has a turn. Going
once around such a cycle would therefore give \(r(e)<r(e)\).

The certificate checks are coverage of all physical forced edges by
the initial layer and the straight and turn implications on all
fourteen charts. They are width-parametric region checks, with the
actual marking rules furnishing the physical coverage. The
corresponding Lean results are \texttt{table\_input\_coverage} and
\texttt{charts\_closed}; the exported \texttt{zipper\_routes} expresses
the conclusion dually, as reachability of the exterior from each
bounded face using edges dual to unforced grid edges. Together with
the finite replay these give \nolinkurl{squareScore_lower_residue_two}.
\end{proof}

\needspace{9\baselineskip}
\subsection{The unrestricted overlap stencil}

\begin{lemma}[Period-three upper certificate]
\label{lem:residue-two-stencil}
For \(n=3k+2\geq20\), every \(F\) with \(E(F)\) acyclic satisfies
\begin{equation}
 |F|\leq R(n):=\frac{n^2}{3}+\frac{20n}{21}-\frac{67}{42},
 \qquad
 \lfloor R(n)\rfloor=U(k).
 \label{eq:residue-two-rational}
\end{equation}
\end{lemma}

\begin{proof}
Orient each component of the forced forest towards a root, choosing
the northwest corner as root of its component. Use the star and
patch records defined in Section~\ref{sec:residue-zero}. In any
patch read from the forest, the internal forced edges are acyclic.
Adjacent stars agree on the marks at the two endpoints and on the
status of their common edge (unforced or oriented in one of the
two directions).
Each star and patch agree on the vertex and neighbor bits they both
see. Adjacent patches agree on their six shared bits.

The rational stencil assigns signed prices to these three agreement
relations, as well as normalization prices at stars and patches.
Let \(c\) count the corners that are \emph{sinks} (vertices with no
outgoing edge). Each corner maps to northwest in two of the eight
square isometries. Thus four times the average northwest-sink
indicator is \(4(2c/8)=c\geq1\), since we rooted a component at
northwest. This row has multiplier \(-9/14\). We apply the eight-image average
to the price of each physical occurrence, carrying its labels and
arrow along with the image. Let \(s_v\) be the resulting star price
(including its averaged sink charge) minus its central mark bit, and
let \(p_A\) be the resulting patch price. These are the star and
patch \emph{slacks}; the certificate checks that each is nonnegative.
The exact ledger is
\begin{equation}
 R(n)-|F|=\sum_v s_v+\sum_A p_A+\frac{9}{14}(c-1).
 \label{eq:residue-two-ledger}
\end{equation}
In this identity, signed agreement terms cancel in pairs at physical
incidences. The star sum includes \(-9c/14\) in actual sink charges.
The fixed bound \(R(n)\) uses the charge \(-9/14\) for one corner sink.
The last term in the ledger is the difference between the fixed and
actual charges. This averaging requires no symmetry of \(F\).

Here is the scope of the finite price checks. For an axis of length
\(L\), the index \(i\) has type \(i\) if \(i<d\), type
\(2d+3+i-L\) if \(i\geq L-d\), and type \(d+((i-d)\bmod 3)\)
otherwise. Use \(L=n\) for stars and \(L=n-2\) for patch origins.
The normalization types have depths \(6\) and \(5\), respectively,
while agreement prices use depth \(2\). The finer types determine the
coarse types at the required offsets and determine missing incidences
at a wall. Reflection exchanges the end types and acts on bulk phases
according to \(L\bmod 3\). Thus the applicability and the
eight-image price of a local configuration transport from a
representative of its type. The Lean replay checks \(s_v,p_A\geq0\)
at sides \(20\) and \(23\), transporting from \(23\) to \(23+3j\).
The constant part of the ledger is the sum of the normalization
prices, minus \(9/14\). End types occur once per axis; each bulk phase
gains one occurrence for each increment of three in \(n\). Summing
the Cartesian products of those multiplicities at \(n=20+3j\) gives
\(2111/14+(300/7)j+3j^2=R(n)\).
The theorem \texttt{physical\_rational\_upper} in \texttt{StencilUpper}
assembles these checks with the physical cancellation.

Since \(c\geq1\), the ledger gives the rational upper. Substituting
\(n=3k+2\) gives \(R(n)-T(k)=(23-2k)/14\). If \(k-5=7a+r\) with
\(0\leq r\leq6\), this is \(-a+(13-2r)/14\), which proves the
floor identity.
\end{proof}

\subsection{What attaining the integer upper would force}

For the rest of the upper proof let \(n=35+42u\), \(k=11+14u\),
\(u\geq0\), and suppose that \(E(F)\) is acyclic with
\begin{equation}
 |F|=U(k)=440+1020u+588u^2 .
 \label{eq:residue-two-forbidden-score}
\end{equation}
Here \(U(k)=\lfloor R(n)\rfloor\) is the candidate score we will
rule out. It lies \(1/14\) below \(R(n)\); the optimum lies one
vertex below \(U(k)\). Sides \(35\) and \(56\) illustrate why rounding
alone cannot explain the exception: \(R(35)=440+1/14\) and
\(R(56)=1097+1/14\), yet the construction attains \(1097\) at side
\(56\), while \(440\) is impossible at side \(35\).
We call a star or patch with positive slack a
\emph{defect}, and a perimeter edge with two unmarked endpoints a
\emph{gap}.

\begin{lemma}[Exceptional equality forcing]
\label{lem:residue-two-frame}
Under \eqref{eq:residue-two-forbidden-score}, all four corners are
marked and all forced edges lie in a single tree component. Rooting
that component at the northwest corner gives exactly one defect,
of slack \(1/14\). Every side is marked at distances
\(3,\ldots,n-4\) from either end, and no site at distance one from
the perimeter is marked. At each corner, read the two sites on
the horizontal arm and then the two on the vertical arm, in order
of increasing distance from the corner on each arm
(Figure~\ref{fig:corner-word}). This gives
one of the words
\[
 0011,\qquad 0111,\qquad 1100,\qquad 1101 .
\]
There are either one or two gaps. With one gap there is no inward
perimeter arrow. With two gaps there is exactly one inward perimeter
arrow, and its star is the unique defect.
\end{lemma}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=7mm,y=-7mm,every node/.style={font=\small}]
    \draw[gray!65] (0,2.35)--(0,0)--(2.35,0);
    \draw[very thick] (1,0)--(2,0);
    \foreach \x/\y in {0/0,0/1,0/2}
      \fill (\x,\y) circle (2pt);
    \foreach \x in {1,2}
      \filldraw[fill=white] (\x,0) circle (1.6pt);
    \node[above] at (1,0) {\(1\)};
    \node[above] at (2,0) {\(2\)};
    \node[left] at (0,1) {\(3\)};
    \node[left] at (0,2) {\(4\)};
    \node[below] at (1.5,0) {gap};
    \node[anchor=west,align=left] at (2.8,1.1)
      {Read positions \(1,2,3,4\):\\\(0,0,1,1\).};
  \end{tikzpicture}
  \caption{Reading a corner word, shown at the northwest corner.
    Filled circles are marked. The marked corner is outside the word;
    the thick edge between positions \(1\) and \(2\) is the gap.}
  \label{fig:corner-word}
\end{figure}

\begin{proof}
A second corner sink would contribute \(9/14\) to
\eqref{eq:residue-two-ledger}. If a different component contains a
mark, orient it towards that mark. A marked noncorner sink costs
more than \(1/14\), by a star-table check, and the corner-sink
penalty handles a marked corner in that component. Hence all marks
and thus all forced edges are in the chosen corner component.
All four corners belong to it: another corner outside it could
itself be chosen as a second corner sink. If a corner is unmarked,
it has a marked neighbor because it belongs to the nontrivial
component. Rerooting there produces an unmarked corner sink with
a marked neighbor, whose checked slack also exceeds \(1/14\).
These tests are the physical implications
\texttt{all\_active\_reachable} and \texttt{corners\_marked}.

Root the component at northwest again. It contains all four corners,
so \(c=1\). The checks in
\texttt{ExceptionalPropagation} restrict the occurrence slacks,
in units of \(1/14\), to \(0,\tfrac12,\tfrac34,1\).
They use ranked messages on matching star--patch incidence labels:
an occurrence outside the allowed set would force a positive message,
and matching across incidences would then force a strictly
descending sequence of positive ranks. A contribution of \(3/4\)
would leave \(1/4\) of the total weight one, less than any positive
contribution. Thus the only profiles are a full defect or two
half-defects.

The parity check for the latter profile assigns an auxiliary signed integer weight to
each occurrence. The sum on the physical board is one: the
agreement contributions cancel and one constant boundary term
remains. Every local occurrence of slack zero or one half is checked
to have even auxiliary weight for this rooting. Thus the
two-half-defect profile is impossible
(\texttt{single\_defect}, using \texttt{physical\_sum\_one}).

A second ranked incidence check, using only stars and patches of zero
or full slack and the marked corners, gives the side, next-ring and corner
conditions in the statement. It also checks that a perimeter star
has full slack exactly when its arrow points inward. Each listed
corner word leaves every perimeter vertex marked or adjacent to a
mark on the perimeter. All \(4n-4\) such vertices therefore lie in
the root component. If there are \(g\) gaps, \(4n-4-g\) of their
arrows orient forced perimeter edges. There are \(4n-5\) outgoing
arrows from perimeter vertices altogether: the northwest root is
the only perimeter vertex without one. The remaining \(g-1\) arrows
point inward. Each inward arrow gives a distinct full-slack
perimeter star. Since there is only one defect, there is at most
one inward arrow. Hence the perimeter has one gap with no inward
arrow, or two gaps with one inward arrow.
This is the ledger used in \texttt{frame\_of\_score}.
\end{proof}

\subsection{Excluding the exceptional frames}

\begin{proposition}[Two-gap exclusion]
\label{prop:residue-two-two-gap}
For every \(u\geq0\), no forest of score
\eqref{eq:residue-two-forbidden-score} has two gaps.
\end{proposition}

\begin{proof}
Call a corner \emph{open} if its word is \(0011\) or \(1100\):
the two zero bits on one arm give a gap. The other words,
\(0111\) and \(1101\), are \emph{closed}. The two gaps are thus
at distinct corners. The physical corner exchanges normalize
each corner to a canonical open or closed word while
preserving the score, acyclicity, and the corners at which the gaps
occur. The acyclicity check uses the two attachment vertices of
each exchanged box: reflection preserves the local connection
relation on these two vertices, so gluing back the unchanged
exterior cannot create a cycle. Rotation of the resulting square
gives a four-corner code read clockwise from northwest, using
\(0\) for an open corner and \(1\) for a closed one. The code is
\(0011\) for adjacent open corners or \(0101\) for opposite open
corners. Each digit here describes an entire corner.

For the opposite case \(0101\), the certificate in
\texttt{Opposite0101.Exclusion} reads a north strip and a west strip
of seven sites in depth from the same board. Price and frame
constraints put successive column pairs in checked suffix sets,
including at the repeated middle seam. The two sets of possibilities
at the junction are incompatible with agreement on the shared
corner.

For the adjacent case \(0011\), the local coverage certificate
supplies, around the forced exit column, a physical strip of nine
columns whose successive triples of \(3\times3\) tiles obey the
checked band tables. Each pair of neighboring triples uses the
same middle masks in the two overlapping table entries. The
frontier state records the current mark row, the connectivity
partition (including a root label), and whether a component contains
a mark or can reach the root or a side of the strip. The physical
transfer proves that the actual rows survive the update: a cycle
cannot occur, and a marked component cannot disappear from the
frontier with neither root nor side access. With the prescribed
north input, the middle update reaches a fixed set of \(13\)
states after one middle step. The two southern updates leave
the empty set. This finite check and the physical invariant are
combined in \texttt{TwoGapFrontierExclusion}; the fixed set permits
any positive number of middle steps, including the count on side
\(35\).
\end{proof}

\begin{proposition}[One-gap exclusion]
\label{prop:residue-two-one-gap}
For every \(u\geq0\), no forest of score
\eqref{eq:residue-two-forbidden-score} has one gap.
\end{proposition}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.58cm,y=-.59cm,every node/.style={font=\small}]
  \node[anchor=west] at (0,-.5) {(a) One row of \(3\times3\) tiles};
  \foreach \x/\c in {0/2,1/2,2/2,4/1,5/1,6/1,8/0,9/0,10/0} {
    \draw[gray!65] (\x,0) rectangle ++(1,1);
    \foreach \i in {0,1,2}
      \fill ({\x+(\c+.5)/3},{(\i+.5)/3}) circle (1pt);
  }
  \node[align=center,inner sep=0pt,font=\scriptsize] at (3.5,.5) {3\\tiles};
  \node[align=center,inner sep=0pt,font=\scriptsize] at (7.5,.5) {3\\tiles};
  \node at (1.5,1.4) {west run};
  \node at (5.5,1.4) {middle run};
  \node at (9.5,1.4) {east run};

  \node[anchor=west] at (0,2.45) {(b) Two histories in the eastern suffix};
  \draw[thick] (0,3.2)--(11,3.2);
  \node[below=2pt] at (5.5,3.2) {north perimeter};
  \draw[dashed] (0,5.35)--(11,5.35);
  \node[anchor=west,fill=white,inner sep=1pt] at (.2,5.35) {cut};
  \draw[thick] (3,4.15)--(3,5.9) (8,3.2)--(8,5.9);
  \fill (8,3.2) circle (1.6pt) (3,4.15) circle (1.6pt);
  \node[right] at (3,4.3) {ends inside};
  \node[right] at (8,4.3) {attached above};
  \node at (3,6.3) {\(t\leq q\)};
  \node at (8,6.3) {\(t>q\)};
\end{tikzpicture}
\caption{The long-fan check. (a) The three runs repeat tiles with
marks in the right, middle and left columns, respectively. The two breaks
are fixed three-tile transition words, drawn in compressed form. (b) Schematic
forced paths in the eastern suffix at the cut, with tile column
\(t\). A path ending inside can be dropped above the cut only
after checking that its upper component has no other crossing.}
\label{fig:one-gap-fan}
\end{figure}

\begin{proof}
The forced perimeter is now one path. An interior component can
attach to it at most once, since two attachment edges together with
the interior path and the intervening perimeter subpath would form
a cycle. All perimeter stars are uncharged. The seven-layer
certificate in \texttt{L7Exclusion} tests the two arms of the gap
corner with their common junction; it excludes a charged patch even
if the patch lies outside the tested arms. The full defect is
therefore a star at an isolated, unmarked site. In the view furnished
by \texttt{ShortSeed}, its zero-based coordinates are
\((2,2+3q)\), where \(q\) is odd and \(1\leq q\leq k-2\).
In these coordinates the northern tile of index \(j\), \(0\le j<k\),
has upper-left site \((1,1+3j)\). Its center is marked for \(j<q\);
its mask is \(64\) for \(j=q\) and \(72\) for \(j>q\), with row-major
bit indices starting at zero. The seed also retains the orientation
with one owner for each forced edge. Here an owner is the
endpoint whose arrow traverses that edge.

For \(u=0,1,2\), the physical scans assembled in \texttt{ShortEarly}
exclude all seed indices. For \(u\geq3\), the reduction is from a
hypothetical equality board to an index \((u,q)\) in a finite list.
The seed locates \(q\) on the north side, and the \emph{fan} is the
pattern of marks forced below it in the normalized view. The
geometric exclusions determine which indices can survive; the final
finite check tests whether there are any such indices.
\begin{itemize}
\item For a long fan (\(q\geq57\)), a row of tiles has three runs
  separated by fixed transition words, as in
  Figure~\ref{fig:one-gap-fan}(a). Two consecutive rows of tiles
  determine the next row by a checked transition. As the tile-row
  index increases by one, the run lengths change by \((3,-6,3)\).
  Iteration up to
  \(Y=\lfloor(q-15)/6\rfloor\) exposes the eastern suffix of parallel
  forced paths. At the cut, these paths have two histories
  (Figure~\ref{fig:one-gap-fan}(b)):
  its columns through \(q\) have separate paths that end inside
  the board; its columns east of \(q\) lead to their own
  north attachments. The transfer to the next strip keeps track of
  this difference. A dangling path may be omitted above the cut only
  after checking it has no other crossing; a rooted path keeps its
  perimeter connection.
\item Checked windows advance these fronts using the actual mark
  masks, edge owners and attachments where required. The admissible
  transfers are scheduled only with the appropriate margins.
  When a suffix reaches the checked south caps, its retained north
  connection is incompatible with the forced continuations at the
  cap. The width and height tests, together with the alternate
  collision and boundary cuts, restrict any remaining long failure
  to a finite list of index pairs \((u,q)\).
\item For \(q<57\), short north scans, buffered rooted suffixes,
  and boundary and birth cuts supply the corresponding coverage.
  The last north-strip cuts are at \((u,q)=(3,49),(3,51)\).
  They retain the actual east and west boundary prices and read
  the dangling seals and the north connections at the row-nine
  cut in tile coordinates. At \(q=49\) the transfer starts at
  column \(26\); at \(q=51\) the plain suffix starts at \(27\)
  and a restart supplies the input for the longer transfer.
  Both lead to checked southern obstructions.
\end{itemize}
In \texttt{ScoredFanFailure}, the theorem
\nolinkurl{failure_from_score} supplies the seed and a surviving
obstruction on the same board. The theorem \nolinkurl{fanFailure_index}
then puts its index in the list \texttt{pendingFanIndices}.
The check \nolinkurl{pendingFanIndices_empty} verifies that this
finite list is empty, which rules out the seed for every \(u\geq3\),
including side \(161\).
\end{proof}

Propositions~\ref{prop:residue-two-two-gap}
and~\ref{prop:residue-two-one-gap}, applied to
Lemma~\ref{lem:residue-two-frame}, exclude the single candidate
score \(U(k)\) on \(k\equiv11\pmod{14}\). At every other \(k\geq6\)
Lemma~\ref{lem:residue-two-stencil} already gives the upper in
\eqref{eq:residue-two-value}; Proposition~\ref{prop:residue-two-lower}
supplies the matching lower in all phases, by Lemma~\ref{lem:forced}.
For the small sides the
proofs through side \(5\), the separate finite checks on sides \(8\)
and \(11\), and direct stencil replays at \(14\) and \(17\) give the
values stated above. The residue-two assembly is the branch of
\texttt{GridGraphs.Results.SquareFormula} using these bounds and
the empty fan index list.

\section{Boundary contribution}

The bulk term \(n^2/3\) is common to all three residue classes, but
the linear term is not. In fact Theorem~\ref{thm:square} gives
\[
  \lim_{\substack{n\to\infty\\ n\equiv s\pmod 3}}
     \frac{P(n)-n^2/3}{n}
    =
    \begin{cases}
      1 & s=0,\\
      11/10 & s=1,\\
      20/21 & s=2 .
    \end{cases}
\]
The one-vertex exception in the third class is invisible to this
limit. Its proof required analyzing which physical forests could
come within \(1/14\) of the rational upper bound, beyond what the
upper bound itself can decide.

\section*{Acknowledgments and AI disclosure}

I thank Dong Kim for introducing me to the problem. Large language
models substantially assisted the research, including development of
the repository's code and formal proof. This manuscript was drafted
with language models from the project's sources and proof notes.
The verification appendix describes the checks on which the theorem
relies.

This paper is licensed under the
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons
Attribution 4.0 International License (CC BY 4.0)}.

\appendix
\raggedbottom
\section{Verification and reproducibility}\label{sec:reproducibility}

\paragraph{Source and toolchain.}
The \href{https://github.com/map9959/grid-graphs/tree/6fc87a38777650b7d092b2f0f2fa8a786d3c5db8}{public verification snapshot}
is Git commit \nolinkurl{6fc87a38777650b7d092b2f0f2fa8a786d3c5db8}.
It contains the Lean sources, the finite certificate inputs, and the
standalone Python tree generator. The file \nolinkurl{lean/lean-toolchain}
selects Lean 4.33.1 (with its bundled Lake); \nolinkurl{lean/lake-manifest.json}
pins mathlib 4.33.1 at commit
\nolinkurl{0df444a360eaa60ab8c11dca51a86af692955474} and locks the other Lean
dependencies. The commands below use a POSIX shell on x86-64 Linux, Git,
Elan, and \texttt{xz} on the executable search path. The reference versions
are Lake \texttt{5.0.0-src+819816b}, XZ Utils 5.4.5, and Python 3.12.3
(for the generator and the independent output check).

\paragraph{Proof replay and axiom audit.}
For a fresh checkout use the commands below. The optional cache step
obtains precompiled mathlib artifacts. Keep the checked-in manifest.
\begin{verbatim}
git clone https://github.com/map9959/grid-graphs.git
cd grid-graphs
git checkout --detach 6fc87a38777650b7d092b2f0f2fa8a786d3c5db8
cd lean
lean --version
lake --version
lake exe cache get
LEAN_NUM_THREADS=4 lake build \
  +GridGraphs.Results.SquareFormula:olean
lake env lean --stdin <<'LEAN'
import GridGraphs.Results.SquareFormula
#check GridGraphs.maxPreserved_square_exact
#print axioms GridGraphs.maxPreserved_square_exact
#eval GridGraphs.squareScore 161
LEAN
\end{verbatim}
The theorem equates \nolinkurl{GridGraphs.maxPreserved} at \((n,n)\)
with \nolinkurl{GridGraphs.squareScore} at \(n\), for every natural \(n>0\).
Its transitive \verb|#print axioms| output includes the three standard
axioms \verb|propext|, \verb|Classical.choice|, and \verb|Quot.sound|,
as well as the axioms generated by \nolinkurl{native_decide} for finite
computations (listed with \nolinkurl{_native.native_decide} in their names).
It contains no \verb|sorryAx|. The command above prints the complete
list for the pinned snapshot; the final line evaluates the formula to
\(8791\).

\paragraph{Map from the statement to the proof.}
In \verb|GridGraphs|, \verb|numPreserved| counts vertices of unchanged
degree in a spanning tree of \verb|gridGraph| on \verb|Fin m| $\times$
\verb|Fin n|; \verb|maxPreserved| maximizes this count over spanning trees.
\nolinkurl{maxPreserved_eq_maxForcedAcyclic} identifies this maximum with the
largest vertex set whose incident grid edges form a forest;
\verb|SquareMaskScore| expresses existence at a specified cardinality.
\verb|squareScore| evaluates the piecewise formula, and
\verb|ExactSquareFormula| asserts its equality with the maximum at
every positive side.

The file \nolinkurl{GridGraphs/Results/SquareFormulaAssembly.lean}
combines the small cases, \nolinkurl{ResidueZero.maxPreserved_three_mul},
\nolinkurl{maxPreserved_residue_one}, and the residue-two bounds.
The latter use \nolinkurl{squareScore_lower_residue_two} and
\nolinkurl{ResidueTwoUpper.Stencil.upper_of_remaining}, with separate
small-side bounds. In \nolinkurl{SquareFormulaFanResidual.lean},
\nolinkurl{exactSquareFormula_of_pending_fans} reduces the outstanding
exclusions to failures at listed indices of the same physical forest.
In \nolinkurl{ResidueTwoUpper/OneGap/ScoredFanFailure.lean} (relative to
\texttt{lean/GridGraphs/}), \nolinkurl{pendingFanIndices_empty} checks that
the list left after the geometric reductions and finite cuts is empty.
\verb|exactSquareFormula| applies that fact in the final module
\nolinkurl{GridGraphs.Results.SquareFormula}, which exports
\nolinkurl{maxPreserved_square_exact}.

\paragraph{What the certificate replay trusts.}
Lean checks the graph-to-certificate reductions and the implications
from successful checks. For instance, the side-eight proof checks the
stored LRAT refutation using Lean's LRAT checker and its soundness
theorem. For the southern-cap coverage, Lake tracks the compressed
witness \nolinkurl{SouthCapCoverageAll.xz} and loads the native checker.
The file \nolinkurl{lean/SouthCapCertificate.lean} decompresses the
checked-in input, replays reverse unit propagation, and invokes
\verb|rup_sound| to justify the resulting coverage statement. This
component can also be replayed on its own from \texttt{lean/}:
\begin{verbatim}
LEAN_NUM_THREADS=4 lake build +SouthCapCertificate:olean
\end{verbatim}
The stored certificates are inputs to the replay; no external SAT or
LP solver is needed. The closed propositions discharged by
\verb|native_decide| rely on the correctness of Lean's native
evaluation and execution environment in addition to kernel checking of
the surrounding proof. The Python generator plays no role in this
proof replay.

\paragraph{Independently checking a generated tree.}
From the repository root, run the commands below. The checker reads
only the emitted JSON and takes the side and target score independently:
here \(161=3\cdot53+2\), with target \(8791\) from the formula. For
another side, change both commands and supply its target from the
piecewise formula or small-side table.
\begin{verbatim}
python3 -B generate_square_tree.py 161 > tree.json
python3 -E - 161 8791 tree.json <<'PY'
import json
import sys

n, target = map(int, sys.argv[1:3])
with open(sys.argv[3], encoding="utf-8") as file:
    tree = json.load(file)
assert n > 0 and tree["side"] == n
adj = {(r, c): set() for r in range(n) for c in range(n)}

def vertex(pair):
    r, c = pair
    assert type(r) is int and type(c) is int and (r, c) in adj
    return r, c

for a, b in tree["edges"]:
    u, v = vertex(a), vertex(b)
    assert abs(u[0] - v[0]) + abs(u[1] - v[1]) == 1
    assert v not in adj[u]
    adj[u].add(v)
    adj[v].add(u)
assert len(tree["edges"]) == n*n - 1

seen, stack = {(0, 0)}, [(0, 0)]
while stack:
    for v in adj[stack.pop()] - seen:
        seen.add(v)
        stack.append(v)
assert len(seen) == n*n

full = {(r, c) for (r, c), nbrs in adj.items()
        if len(nbrs) == sum((r > 0, r+1 < n, c > 0, c+1 < n))}
reported = list(map(vertex, tree["full_degree_vertices"]))
assert full == set(reported)
assert len(reported) == len(full) == tree["score"] == target
print(f"verified side {n}, score {target}")
PY
\end{verbatim}
Connectivity and the distinct-edge count certify that the emitted
subgraph is a spanning tree. Its exact full-degree set is recomputed
from adjacency, and its optimality follows by comparison with the
proved upper bound.


\begin{thebibliography}{9}
\bibitem{bhatia2000}
R.~Bhatia, S.~Khuller, R.~Pless, and Y.~J.~Sussmann,
\emph{The full-degree spanning tree problem},
Networks \textbf{36} (2000), no.~4, 203--209.
\newblock \href{https://drum.lib.umd.edu/handle/1903/497}{Open technical report}.

\bibitem{broersma2000}
H.~Broersma, O.~Koppius, H.~Tuinstra, A.~Huck, T.~Kloks, D.~Kratsch,
and H.~M\"uller,
\emph{Degree-preserving trees},
Networks \textbf{35} (2000), no.~1, 26--39.
\newblock \href{https://research.utwente.nl/en/publications/degree-preserving-trees/}
  {Publication record}.

\bibitem{acquaviva2023}
S.~Acquaviva, \emph{The Full Degree Spanning Tree Problem},
M.S. thesis, Montclair State University, 2023.
\newblock \url{https://digitalcommons.montclair.edu/etd/1292}.

\bibitem{acquavivaBal2024}
S.~Acquaviva and D.~Bal,
\emph{Full degree spanning trees in random regular graphs},
Discrete Appl.\ Math.\ \textbf{353} (2024), 85--93.
\newblock \href{https://doi.org/10.1016/j.dam.2024.04.010}{DOI}.

\bibitem{lucena2024}
A.~Lucena and A.~S. da Cunha,
\emph{Stable set reformulations for the degree preserving spanning tree
problem}, European J.\ Oper.\ Res.\ \textbf{319} (2024), no.~1, 50--61.
\newblock \href{https://doi.org/10.1016/j.ejor.2024.06.031}{DOI};
\href{https://ars.els-cdn.com/content/image/1-s2.0-S0377221724005113-mmc1.pdf}
  {Supplement}.

\bibitem{daCunha2015}
A.~S. da Cunha, L.~Simonetti, A.~Lucena, and B.~Gendron,
\emph{Formulations and exact solution approaches for the degree preserving
spanning tree problem}, Networks \textbf{65} (2015), no.~4, 329--343.
\newblock \href{https://doi.org/10.1002/net.21590}{DOI}.
\end{thebibliography}
\end{document}